\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox,mathtools}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={From Transmission to Propagation at the Integer Quantum Hall Transition},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\theoremstyle{plain}

\theoremstyle{remark}

\begin{document}

\title{From Transmission to Propagation at the Integer Quantum Hall Transition}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 3 January 2027; first edition 31 December 2026}

\begin{abstract}
For the single-channel Chalker-Coddington network with independent static uniform link phases, how accurately does a finite sample measure the attenuation rate on the plane? We prove a power bound on the absolute error, uniform in detuning through equal turns. It applies to the smallest positive cylinder exponent, to log conductance in mean absolute deviation for all even lengths \(N\ge M^{4/5}\) at circumference \(2M\), and to a relative entropy of spectral weights on a closed torus. A joint choice of size and detuning retains the upper and lower critical indices and, for a finite index, any leading logarithmic power. The planar rate is positive exactly in the regime of exponential dynamical localization. At equal turns it vanishes. For \(|x|R^2\) small and any starting link, the mean probability at distances at least \(cR\), summed up to time \(CR^2\), has a uniform positive lower bound. A boundary projection rank, a first-exit delay bound and a comparison with uncut dynamics give this conclusion. Published size windows yield effective indices near 2.60. Their order-one conductance peaks probe rates below the resolution of the absolute estimate. Whether every sufficiently small nonzero detuning localizes, whether the bulk index is finite, and whether a leading logarithm occurs remain open.
\end{abstract}
\maketitle
\section{The measurement and its limits}
The network \cite{addCC} describes quantum tunnelling between chiral trajectories near an integer Hall plateau transition. At fixed width even the most transmitting channel localizes \cite{addABJ}. At fixed aspect ratio the conductance instead exhibits a narrow peak \cite{addG}. A third measurement starts from a closed sample and compares the weights of the \emph{same} eigenstate at two links \cite{addJMZ,addKZ}. We ask which of these measurements determine a common two-dimensional rate, and what a vanishing rate implies for a pulse on the plane.

At vertices \((i,j)\in\mathbb Z^2\) of even parity the horizontal links enter and the vertical links leave; interchange the axes at odd vertices. Each link carries one complex amplitude. A unitary node turns it right or left with moduli

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle t=\frac{e^x}{\sqrt{1+e^{2x}}},\qquad
 r=\frac1{\sqrt{1+e^{2x}}},\qquad x=\log(t/r).$}\end{equation*}
The propagation phase of each directed link is sampled independently from Haar measure on the unit circle and is reused on every visit. Node row and column phases are absorbed in these phases and external channel conventions. Write \(U\) for the scattering without phases, \(Z\) for diagonal phase multiplication and \(V=UZ\) for one step. The disorder is homogeneous. An imposed interface between regions of opposite chirality \cite{addABJI} and the anisotropic chain with a slow twist \cite{addMT} pose different transport problems.

Use layer coordinates \(u=i-j,\ v=i+j\). Unless specified, distance between links is the maximum norm of their midpoint displacement in these coordinates. A cylinder with \(v\) periodic modulo \(2M\) has \(M\) channels in each direction. With ideal ends let \(T_{N,M}\) be its left-to-right transmission block through \(N\) vertex layers. Use natural logs, the operator norm and dimensionless conductance:

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle L_{N,M}=-\log\|T_{N,M}\|,\qquad
 g=\operatorname{tr}(T_{N,M}^* T_{N,M}),\qquad
 Y_{N,M}=-\frac{\log g}{2N}.$}\end{equation*}
The ordered limits at fixed \(x\) are

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \lambda_M(x)=\lim_{\substack{N\to\infty\\N\ {\rm even}}}
            \frac{\mathbb E_x L_{N,M}}{N},\qquad
 m(x)=\lim_{M\to\infty}\lambda_M(x),\qquad
 \xi(x)=\lim_{M\to\infty}\lambda_M(x)^{-1}=1/m(x).$}\tag{M1}\end{equation*}
We take \(1/0=+\infty\). The detuning is sent to zero \textbf{after} these limits. One unit is one vertex layer. The width of \cite{addCC} is \(2M\); one transfer generator in \cite[Eq. (7)]{addABJ} advances two layers, as does a slice in \cite{addSO}, whose detuning is \(-x\).

For expanding transfer log singular values \(H_j\), flux conservation gives transmission singular values \(\operatorname{sech}H_j\) \cite{addSadel}. Thus \(L_{N,M}=\log\cosh(\min_j H_j)\), within \(\log 2\) of the smallest expanding log singular value. At fixed \(M\), \(L_{N,M}/N\) converges almost surely and in mean to the smallest positive Lyapunov exponent. In contrast, alternating single-layer transmission determinant moduli \(t^M,r^M\) and the zero circle mean of the join log determinant give

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \frac1M\sum_{j=1}^M\lambda_{j,M}
       =\tfrac12\log(1/(tr))=\tfrac12\log(2\cosh x),\qquad
 \lambda^{(2)}_{j,M}=2\lambda_{j,M}.$}\tag{M2}\end{equation*}
The positive exponents are ordered from largest to smallest, with \(\lambda_{M,M}=\lambda_M\). The superscript denotes a two-layer product step. The mean at zero stays at \((\log2)/2\) per layer while the minimum tends to zero. Numerical lengths in product steps are half their values in layers.

The planar proof, numbered (S1)-(S40), gives the width limit and finite-square characterization of Wen \cite{addW}. The quantitative proof, numbered (1)-(39), gives the uniform errors, dynamics, conditional flow and calculations below. The stronger boundary probability estimate in its Section 7.1 serves both proofs.

\section{The plane and a finite exit experiment}
\textbf{Theorem 1 (width limit and critical divergence \cite{addW}).} For every finite real \(x\), (M1) exists. The rate \(m\) is finite, continuous, even and nonnegative, with \(m(0)=0\). For some \(\delta,c_0,C>0\), all large \(M\) and all sufficiently small \(|x|\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \lambda_M(x)\le C(M^{-2\delta}+|x|^\delta),\qquad
 \xi(x)\ge c_0|x|^{-\delta}\quad (x\ne0).$}\tag{M3}\end{equation*}
There is a finite \(x_1\) such that \(0<\xi(x)<\infty\) for all \(|x|\ge x_1\). A finite-square test for the periodic-cylinder limit gives this last assertion. Planar localization near deterministic loops was proved in \cite{addABJ2}; the strip in its Theorem 2.1 has elastic boundaries.

To state the test, retain feedback on a deterministic finite set of links \(F\), replacing phases elsewhere by zero in \(Z_F\). With source \(b\) and target \(a\), define

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle W_F=(1-UZ_F)^{-1}U=(U^*-Z_F)^{-1},\qquad
 D_F(a,b)=-\log|W_F(a,b)|\quad(a\ne b).$}\end{equation*}
Set null-step cost to zero and missing-entry cost to infinity. External scattering is unitary. A source inside the feedback set can be amplified. The exact planar formula for a fixed forward link \(b\) and the same-type translate \(b_n=b+(n,0)\) is

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle m(x)=\inf_{\substack{n>0\ {\rm even}\\F\ {\rm finite,\ deterministic}}}
           \frac{\mathbb E_x D_F(b_n,b)+\log2}{n}.$}\tag{M4}\end{equation*}
\textbf{Theorem 2 (finite exit criterion \cite{addW}).} In the layer square \(F_\ell\) of integer midpoint radius \(\ell\) about zero put

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle X_\ell(\theta)=\max_{\substack{|b|\le\theta\ell\\
                       \ell<|e|\le\ell+1}} |W_{F_\ell}(e,b)|,\qquad
 p_\ell(\theta,h;x)=\Pr_x\{X_\ell(\theta)\ge e^{-h\ell}\}.$}\end{equation*}
For every \(0<\epsilon<1/2\) choose \(0<\theta<1/10\) as small as desired with \(\theta\le\epsilon\). For sufficiently small such \(\theta\) there are \(p_*,A_0,\ell_{\min}>0\) independent of \(x\), \(\theta\ell_{\min}\ge10\), such that

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \ell\ge\ell_{\min},\quad h\ell\ge A_0\log\ell,\quad
 p_\ell(\theta,h;x)<p_*
 \quad\Longrightarrow\quad m(x)\ge(1-\epsilon)h .$}\tag{M5}\end{equation*}
Conversely, for \(0<h<(1-\theta)m(x)\) the probability tends to zero as \(\ell\to\infty\). Thus the supremum of the witnessed \((1-\epsilon)h\), including zero and allowing all \(\epsilon\), equals \(m(x)\). Fix compatible constants for \(\epsilon=1/4\) as in (7), (21). The \textbf{first barrier radius} is

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle L_*(x)=\min\{\ell\ge\ell_{\min}:
                  \Pr_x(X_\ell(\theta)\ge\ell^{-A_0})<p_*\},
 \qquad \min\varnothing=\infty .$}\end{equation*}
This is a property of the disorder law. It is finite exactly when \(\xi\) is finite. For \(|x|\le1\) and large finite \(L_*\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle c_1 L_*^a\le \xi(x)\le C_1 L_*/\log L_*,\qquad a>0 .$}\tag{M6}\end{equation*}
\textbf{How the plane selects the best channel.} Restoring a link with phase \(z\) changes an entry \(A\) to \([A+z(BC-AH)]/(1-zH)\), where \(B,C\) connect through that link and \(H\) is its return amplitude when opened. Since \(|H|\le1\), the mean log denominator vanishes and the mean log numerator is the log of the larger coefficient modulus. For \(F\subset G\), \(D_F\ge\mathbb E[D_G\mid Z_F]\), with equality for restoring terminals alone. The same formula bounds the signed mean cost of routing through a link by the two leg means plus \(\log 2\). The positive triangle error and the negative loss have exponential tails. Isolating a short directed path bounds its positive loss even in the presence of returns (S2)-(S6).

On any fixed deterministic increasing exhaustion the resulting uniformly integrable supermartingale gives a planar random cost \(D\). Interlacing two fixed exhaustions identifies their limits. The mean made subadditive by adding \(\log 2\) defines a square-symmetric seminorm \(\mu_x\), independent of terminal type, either zero or a norm, with \(\mu_x(u,v)\ge m(x)\max(|u|,|v|)\). For fixed \(x\), in any square of side \(C_0 n\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \mathbb E\max_{a,b}|D(a,b)-\mu_x(a-b)|=o(n),\qquad
 \mathbb E\max_{a,b}[\mu_x(a-b)-D_F(a,b)]_+=o(n).$}\tag{M7}\end{equation*}
The second estimate is for any prescribed finite open patch there, including holes. Ergodic block averages first handle a fixed mesh; short connections move both endpoints, and conditional Jensen gives the open bound (S8)-(S12). This order controls the pair selected \emph{after} seeing the sample. Pointwise convergence could miss a perfect channel at a random location in every sample.

Repeating an embedded finite piece along a cylinder bounds \(\limsup_M\lambda_M\) by the infimum in (M4). For the lower bound unroll transverse windows of a slab of length near \(M/10\). Every correction on reconnecting its sides contains a first exit controlled by (M7). At a longitudinal join the expected positive log norm of the feedback inverse is at most \(C\log(2M)\), by retaining one independent common phase and applying the Cayley transform to a contraction, even a nonnormal one. Joining arbitrarily many slabs at fixed width gives the reverse inequality (S18)-(S22).

For (M5), two separated exceptional squares cost a squared probability. Otherwise the whole exceptional region can be crossed for the cost of one enlarged jump; each return requires an intervening good step. Iterating with summable relative and additive losses preserves the rate to within \(\epsilon h\). Place the source near the center and the target \textbf{strictly beyond} the unit exterior shell. The direct term vanishes. Exhaust the plane at each fixed radius before taking the axial rate (S29)-(S32). The converse is (M7). Strict finite witnesses persist under small changes of \(x\); together with the infimum (M4) this proves continuity. The four-link loops at either deterministic turning limit give witnesses throughout both tails. The lower bound in (M6) uses the available hops at every smaller scale, by the routing argument in Section 5.

\section{Uniform measurement error}
\textbf{Theorem 3 (open and closed measurements).} For \(|x|\le1\), all sufficiently large \(M\) and \(c=\min(1/25,a/125)>0\) with the routing exponent of (M6), one has

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle |\lambda_M(x)-m(x)|+
 \sup_{\substack{N\ge M^{4/5}\\N\ {\rm even}}}
 \mathbb E_x\left|\frac{L_{N,M}}{N}-m(x)\right|
 \le C M^{-c}.$}\tag{M8}\end{equation*}
The same estimate holds with \(Y_{N,M}\) in place of \(L_{N,M}/N\): \(\|T\|^2\le g\le M\|T\|^2\). Any fixed central quantile of either reading differs from \(m\) by at most \(C_\rho M^{-c}\) for orders in \([\rho,1-\rho]\), \(0<\rho<1/2\). In particular this applies to the negative log of the median conductance divided by \(2N\), also after normalizing that median by its critical value. The additional subtraction has this accuracy since \(m(0)=0\).

On a torus of both layer periods \(4M\), let \(p_j(b)=|\psi_j(b)|^2\) for normalized eigenvectors of \(V\). Take same-type links at even axial separation \(M/2\le d\le M\). Then

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \frac1{2d}\mathbb E_x\sum_j p_j(b)
                    \log\frac{p_j(b)}{p_j(a)}
       =m(x)+O(M^{-c}).$}\tag{M9}\end{equation*}
The two probability distributions here are over the eigenstate index. Opening just \(a,b\) gives the two-port matrix \(S\). The rooted spectral identity of \cite{addKZ} makes half the expected relative entropy exactly \(\mathbb E[-\log|S_{ab}|]\). Varying the phase at \(b\) moves the eigenangle at speed \(p_j(b)\), cancelling the root weight. Averaging the other terminal phase gives the log identity (26)-(27). The quantitative passage from two openings to the plane is needed in addition to this finite identity. An unweighted product of intensities gives another moment.

\subsection{Why a rate is available}
Variance estimates charging every link of a square can leave an order-one error for a single normalized loss. To get (M8) we use two alternatives, determined before sampling. Set \(n\) to the even floor of \(M^{4/5}\).

1. If no barrier has occurred through \(n^{1/100}\), sublinear routing up to that scale gives \(\lambda_M+m\le Cn^{-a/100}\). The finite-slab mean is at most \(N\lambda_M+C\log(2M)\). Nonnegative loss then controls the whole mean absolute error.

2. Otherwise propagate a barrier to radius \(R\asymp n^{1/50}\) with failure probability at most \(n^{-100}\). Around a departure, a commutator across a cut finds a two-leg route of logarithmic excess cost. The residual loss to the target decreases along it. This bounds both its step count and its visits to any one region. The barrier allows replacement of a step of length \(n^{1/3}\) by a local cost in a box of radius \(n^{2/5}\). Impose both visit limits on every configuration before minimizing. Resampling blocks and charging only the old optimizer bounds the squared positive changes by \(Cn^{1.44}\). The lower tail at \(n^{4/5}\) then beats every polynomial in the local optimization (10)-(14).

3. In this second case, conditional Jensen transfers the resulting loss bound from a buffered planar square to any prescribed smaller patch. A core of radius \(n^{9/10}\) must have an exit of rate at most \(m+n^{-1/20}\) with probability at least \(n^{-4}\), or iterating the exit bound would raise the planar rate above itself. The tail bound survives selection over the \(O(n^3)\) pairs. Thus a deterministic segment has nearly optimal mean cost. Repeat it around the cylinder with arbitrary transverse advance. In the other direction cut transverse windows and sum the expected loss deficits over slabs, paying \(O(\log M)\) per join. This works for arbitrarily large \(N\) because only the expectations are summed (15)-(18).

For (M9) the second endpoint is prescribed. Pair the segment of displacement \((d_0,w)\) with one of displacement \((d_0,-w)\). In the original drawing let \(P(i,j)=(j,i)\) and send each arrow \((a,b)\) to \((Pb,Pa)\). Transposition reverses incidence, and the axis swap restores it at unchanged parity. Both operations exchange left and right, preserving their moduli together. Reverse the terminal order and move both terminals by the same bounded offset to match link types. The alternating pieces cancel the transverse displacement exactly. For the lower bound only the radius-\((d-5)\) square and its shell need embed on the torus; the large comparison square stays on the plane (Section 6.2 of the quantitative proof).

\subsection{When absolute accuracy is enough}
If a deterministic log-rate reading has an additional observation error bounded by \(\Delta\), its reported value \(\widehat r\) has total error at most \(E_M=CM^{-c}+\Delta\) with the appropriate constant in (M8) or (M9). Intersect \([\widehat r-E_M,\widehat r+E_M]\) with \([0,\infty)\) for \(m\). If \(\widehat r>E_M\), inversion gives

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle \frac1{\widehat r+E_M}\le\xi\le\frac1{\widehat r-E_M}.$}\end{equation*}
If the interval contains zero, the upper endpoint for \(\xi\) is infinite. For a single random cylinder reading one may replace \(CM^{-c}\) by \(CM^{-c}/\rho\) for coverage at least \(1-\rho\) by Markov's inequality. These formulas require a bound on the constant; the power estimate by itself gives an asymptotic resolution.

Let \(s=\log(1/|x|)\). The true upper and lower indices are the extended limsup and liminf of \(\log\xi/s\); a finite common limit is \(\nu\). Theorem 1 gives a lower limit at least \(\delta>0\) on either side. If \(\xi=C_0|x|^{-\nu}s^\eta(1+o(1))\), two further limits give \(\eta\) and then \(\log C_0\).

For any deterministic reading \(r_M\) in (M8)-(M9), including the mean log or a central quantile, take

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle M=\lceil e^{s^2}\rceil,\qquad b(s)=\max(r_M,e^{-s^{3/2}}).$}\end{equation*}
Use admissible lengths or torus distances at each size. Then

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle -\log b(s)=\min\{\log\xi(x),s^{3/2}\}
                  +O(e^{-cs^2+s^{3/2}}).$}\tag{M10}\end{equation*}
Indeed log after flooring is \(e^{s^{3/2}}\)-Lipschitz, including on negative readings. An additional absolute measurement error \(\Delta(s)\) adds at most \(e^{s^{3/2}}|\Delta(s)|\) to this bound. For a single random cylinder log reading (M10) holds in mean absolute error. In the deterministic prescription the truncation of the ratio is at \(\sqrt s\to\infty\), preserving both extreme limits over all real \(s\to\infty\), even with zeros of \(m\). At finite \(\nu\) the floor is eventually inactive. The next ratio \((-\log b-\nu s)/\log s\) recovers the logarithmic index if it exists; subtracting \(\eta\log s\) from the numerator then tests the intercept. A finite index by itself implies neither of these additional limits.

More economically, at \(M\asymp |x|^{-k}\) a proposed finite law is resolved if \(kc>\nu\) and additional errors are \(o(m)\). At fixed positive aspect and order-one \(g\), the log rate can be of order \(1/M\), much smaller than \(M^{-c}\). This distinguishes the calibrated attenuated tail from a peak-width fit.

\section{Rare transmission and dynamical localization}
\textbf{Theorem 4 (static and dynamic criteria).} At each fixed finite detuning the following properties are equivalent:

1. \(m(x)>0\), or equivalently \(L_*(x)<\infty\).

2. For some \(C,\mu>0\) the expected total variation of each spectral matrix element satisfies \(\mathbb E\sup_{|f|\le1}|f(V)_{ab}|\le C e^{-\mu|a-b|}\), where \(f\) ranges over bounded Borel functions on the circle.

3. \(\mathbb E\sup_{k\in\mathbb Z}|(V^k)_{ab}|\le C e^{-\mu|a-b|}\) for some \(C,\mu>0\) and all pairs on the plane.

4. From one, equivalently any, initial link \(b\), every order \(p>0\) has \(\sup_{k\ge1}\mathbb E M_p(k;b)<\infty\), where

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle M_p(k;b)=\sum_a |a-b|^p |(V^k)_{ab}|^2 .$}\end{equation*}
\textbf{From a barrier to decay.} Starting at the first barrier, iterate the exit recursion a further \(O(\log\log L_*)\) times. At radius \(R\le C L_*(\log L_*)^{D_0}\) the fractional moment of order \(1/8\) of any core-to-shell element is at most \(CR^{-25}\). Convexity and conditional loss ordering give the same bound after removing any subset of feedbacks. In the inverse identity use two disjoint shells, the first exterior shell of radius \(R\) and the inner rim at \(R+3\). Each summand has an inner, a middle and an outer response. The two exposed phases enter neither outer factor. Averaging over them controls the middle resonance; the other two factors use disjoint phase sets. The \(O(R^2)\) pairs still leave a contraction. Iteration yields, for finite feedback sets \(G\) with room for the shells in every periodic direction,

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \mathbb E|W_G(a,b)|^{1/8}\le C e^{-c_2|a-b|/R}.$}\tag{M11}\end{equation*}
On a torus the same rooted identity as in (M9), now with a square root, bounds \(\mathbb E\sum_j\sqrt{p_j(a)p_j(b)}\) by \(C\mathbb E|S_{ab}|^{1/8}\). Trigonometric polynomials agree on exhausting tori by finite propagation. Lower semicontinuity of total variation gives property 2 on the plane (22)-(28). Properties 3 and 4 follow by taking powers and summing the exponential bound.

\textbf{From transmission to a pulse.} At every large \(\ell<L_*\) there is a deterministic pair with separation in \([(1-\theta)\ell,2\ell]\) and fixed finite constants \(P,Q,c_3>0\) such that

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \max_{1\le k\le\ell^P}\mathbb E |(V^k)_{eb}|^2
       \ge c_3\ell^{-Q}.$}\tag{M12}\end{equation*}
The source can be moved to any specified link by symmetry. To see why a finite time suffices, damp the feedback by \(\rho=1-\ell^{-H_0}\) with \(H_0=\lceil A_0\rceil+60\). Opening terminals controls the finite inverse before damping. The resulting change of each entry is below the transmitting threshold on a high-probability event. Sum second moments over all candidate pairs before choosing one. At strict damping the second moment cannot decrease on restoring phases, and a common phase average removes cross terms between different times. The omitted tail after \(\ell^{H_0+1}\) is exponentially small. This proves (M12) with \(P=H_0+1,\ Q=2A_0+3+P\), see (29). If \(m=0\), it gives for \(p>Q\)

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle \max_{1\le k\le T}\mathbb E M_p(k;b)
          \ge c_p T^{(p-Q)/P}$}\end{equation*}
for all large \(T\), proving the converse.

\textbf{What survives averaging.} Fix a large constant \(C_*\) and let \(L_{\rm dyn}\) be the infimum over \(L\ge1\) such that \(\sup_{k\ge1}\mathbb E|(V^k)_{ab}|^2\le C_*e^{-|a-b|/L}\) for every pair, infinite for an empty set. From (M11)-(M12), using \(\ell=\lfloor L_*/2\rfloor\) for the lower bound,

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle c_4\frac{L_*}{\log L_*}\le L_{\rm dyn}
                \le C L_*(\log L_*)^{D_0}$}\tag{M13}\end{equation*}
for large finite \(L_*\) near zero. Thus a finite limiting index of \(L_*\) transfers to \(L_{\rm dyn}\). The wider gap in (M6) matters for \(\xi\).

A rare high-transmission sample has a much larger effect on the arithmetic mean of \(g\) than on its mean log. For example, a probability \(M^{-2}\) of unit transmission amid exponentially small values could dominate the mean at fixed aspect while changing the mean rate by only \(O(M^{-2})\). In the network, summing (M11) over all port pairs and using Jensen on the other side gives for the range of (M8)

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle c_5 m^{2/a}-C\left(\frac{\log M}{N}+\frac1M\right)
 \le -\frac1{2N}\log(\mathbb E g/M)\le m+CM^{-c}.$}\tag{M14}\end{equation*}
When a cylinder is too narrow for the two shells, \(M\lesssim R\lesssim m^{-2/a}\); this accounts for \(C/M\). Keeping the logarithms in \(R\) allows \(2/a\) to be replaced by \((1+\epsilon)/a\) for fixed \(\epsilon>0\).

There is one common asymptotic test. Allowing infinite values,

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \frac{\log\xi}{s}\to+\infty
 \quad\Longleftrightarrow\quad
 \frac{\log L_*}{s}\to+\infty
 \quad\Longleftrightarrow\quad
 \frac{\log L_{\rm dyn}}{s}\to+\infty .$}\tag{M15}\end{equation*}
Equivalently, the middle rate in (M14) on the sizes of (M10) is smaller than every power of \(|x|\). Another equivalent test is (M12) at \(\ell=\lceil |x|^{-\sigma}\rceil\) for \textbf{every} fixed \(\sigma>0\), at all sufficiently small nonzero detunings, with the same \(P,Q,c_3\). In one direction these scales precede the barrier. In the other, \(m\ge |x|^\beta\) along any sequence would force exponential suppression at \(\sigma>2\beta/a\). The comparisons (M6) and (M14) transfer this infinite-index decision without assigning a common numerical finite index.

\section{Propagation near equal turns}
\textbf{Theorem 5 (quadratic time window).} There are positive constants \(b_0,b_1,c_6,C_6\) such that for every initial link \(b\) and every sufficiently large integer \(R\) with \(|x|R^2\le c_6\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \sum_{k=1}^{\lceil C_6 R^2\rceil}
    \mathbb E\sum_{|a-b|\ge b_0R}|(V^k)_{ab}|^2\ge b_1 .$}\tag{M16}\end{equation*}
The left side counts expected occupation \textbf{summed over time}. At \(x=0\), choosing \(R\) comparable to \(\sqrt T\) gives, for every \(p>2\) and all large \(T\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \frac1T\sum_{k=1}^T\mathbb E M_p(k;b)\ge c_p T^{p/2-1}.$}\tag{M17}\end{equation*}
The same conclusions hold up to constants for the unnormalized packet \(f(V)1_b\) with any fixed nonzero smooth quasienergy filter, even in a small arc. For transport moments in a continuum Landau band see \cite{addGKS}. Here a global Haar rotation gives a sum over time shifts weighted by \(|\widehat f_j|^2\); retaining one nonzero term suffices. For small nonzero \(x\), summing an exponential probability envelope over the exterior and the whole time window gives

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle L_{\rm dyn}\ge c_7\,|x|^{-1/2}/\log(1/|x|).$}\tag{M18}\end{equation*}
The bound is on the probability envelope. The stationary length obeys (M3) and (M6). Dividing (M16) by the window length loses one power of time in (M17); a positive diffusion coefficient or order-one far probability at a specific time would require more.

\subsection{The staggered edge}
Figure~\ref{fig:geometry} shows the boundary cuts and the corresponding first-exit construction.
\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{geometry.pdf}
  \caption{Two boundary experiments. (a) Cutting the dashed joins in $P$ isolates independent squares $Q$ and $Q'=Q+(0,20R)$. The marked windows on the left edge have centers $0$ and $20R$. (b) Raising the cut from $-1/2$ to $1/2$ crosses one input. For short scattering the upward flow increases by $1+o(1)$; reflection reverses it and exchanges the cuts. (c) In layer coordinates, a source $b$ in the central square of radius $\theta\ell$ reaches a target $a$ outside the unit shell via a first exit $e$. Solid and dashed arrows represent the two response factors in the first-exit estimate (Supplement, planar proof); the core and shell are enlarged for clarity.}
  \label{fig:geometry}
\end{figure*}

Open the rectangles \(Q=[0,12R]\times[-6R,6R]\) and \(P=[0,12R]\times[-6R,26R]\) in the original vertex coordinates. The latter contains two disjoint copies of the former separated by a translation of \(20R\) in \(j\). For open boundary scattering let \(B(S)\) be the sum of \(|S_{ab}|^2\) over pairs whose boundary vertices have maximum distance at least \(R/10\). Under the conditions of (M16), at least one rectangle satisfies

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \Pr\{B(S)\ge b_*\}\ge p_{\rm edge}>0$}\tag{M19}\end{equation*}
with both constants uniform. This strengthens the long-entry estimate \cite[Proposition 2]{addW}: among \(O(R^2)\) pairs there is then an amplitude at least \(c/R\), also qualifying for the earlier Euclidean cutoff and \(R^{-40}\) threshold.

To see the obstruction, suppose both long masses vanish in probability along \(R\to\infty,\ |x|R^2\to0\). On the left edge even heights are inputs, odd heights outputs. Scatter the projection onto left inputs below a cut and compress it to the nearby output window. The trace defect from being a projection is at most \(5B(S)\). Subtracting the output count below the cut, the local flow is within \(10B(S)\) of an integer. The two cuts at \(1/2\) and \(20R+1/2\) enclose \(10R\) inputs and \(10R\) outputs, so their integers agree with high probability.

At a join, averaging the crossing phases gives the isolated scattering rows on common inputs. The conditional mean squared Hilbert-Schmidt distance between the entire window row matrices, extended by zeros, is at most \(2B(S_Q)\). Truncated conditional Markov bounds transfer the rank across the spectral gap at \(1/2\), without multiplying the error by the window dimension. Thus the two independent isolated integers agree with high probability. For their common law \(\pi\) this forces \(\sum_j\pi_j^2=1-o(1)\).

Reflection interchanges \(x,-x\) and moves the cut past one input and no output. It sends the integer to its complement \(1-j\). In a common gauge and identical phases, opening a link and integrating the Poisson kernel gives \(\mathbb E\|S_x-S_y\|_1\le C n|x-y|\) in trace norm for \(n\) vertices (S17). Hence the ranks at \(x,-x\) agree with high probability. Now \(\pi_j=\pi_{1-j}+o(1)\) uniformly in \(j\), so \(\sum_j\pi_j^2\le\max_j\pi_j\le1/2+o(1)\), a contradiction. This rank argument uses the projection-flow principle \cite{addKitaev,addGNVW} and the ensemble symmetry \cite{addFulga} in a finite open geometry.

\subsection{Two uses of the boundary signal}
\textbf{Stationary loss.} If \(m(0)>0\), (M7) would suppress all these entries simultaneously, contradicting (M19). For the quantitative version, at a distance \(n\) in the original Euclidean drawing choose a smaller rectangle of scale \(\lfloor n/1000\rfloor\). A deterministic choice of two endpoint cells and a parity-corrected rotation give a positive probability of saving a fixed fraction of the route. Select the actual pair using the isolated rectangle. Conditional on it and the exterior, the \(L^{16}\) norm of the \textbf{positive} loss increment on restoring \(k\) crossing links is at most \(C_{16}\sqrt{k}\) (S7). Hierarchical connectors control the selected endpoints; on a fixed straight segment the isolated steps split into finitely many independent families. Induction (S23)-(S27) gives, for some \(3/4<\alpha<1\),

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle \|[D_F(a,b)]_+\|_{16}\le A n^\alpha$}\end{equation*}
for Euclidean midpoint separation at most \(n\), feedback containing the midpoint disk of radius \(100n\) about \(b\), \(|x|\le1\) and \(|x|n^2\) sufficiently small. Insert an even layer step comparable to \(\min(M,|x|^{-1/2})\) into the cylinder comparison. This proves (M3) with \(\delta=(1-\alpha)/2\). Before \(L_*\), the core-to-shell hop replaces the rectangle hop with the same conditional interface control, giving the possibly different exponent \(a\) of (M6).

\textbf{Real time.} For the rectangle supplied by (M19), let \(S_k\) map inputs to first exits at step \(k\). Averaging a common phase and using Parseval gives the expected stationary probability as the sum of expected first-exit probabilities. Unitarity gives \(\sum_{k>T}\|S_k\|_{\rm HS}^2\le n_{\rm int}/T\), where \(n_{\rm int}=O(R^2)\) counts internal links once, over all inputs. Thus at least a constant expected total long transmission remains by \(C_6R^2\). During the last \(\lfloor R/40\rfloor\) times before a long exit the near component cannot reach it by finite propagation. Summing the far component over those times pays for averaging over \(O(R)\) incident links. Finally a path that has exited and returned contains a positive power of an exit-link phase. The pre-exit amplitude is the conditional mean of the full-plane amplitude over those phases. Jensen and link symmetry yield (M16) on the unmodified plane (31)-(33). A stationary resonance of arbitrarily long lifetime cannot account for the entire signal.

\section{Escape, slopes and widths}
The critical trajectory alone does not determine the detuning law. The critical torus moments of Mu, Saberi and Zirnbauer \cite{addM} concern zero detuning. In the marginal scenario \cite{addZ0,addZ}, the parity-odd perturbation in \cite[Section 4]{addZ} is a proposed vortex term; its renormalization in the presence of singular configurations is the missing transverse flow. The following calculation compares two possible responses away from the same critical trajectory.

\textbf{A relevant field.} In this section \(u,v\) denote instead even and odd flow coordinates and \(\tau=\log(L/L_0)\). Along the orbit \(u=u_0(1+2u_0^2\tau)^{-1/2}\), the equation \(\dot v=(y+2b u^2)v\), \(y>0\), gives a gain \(e^{y\tau}(1+2u_0^2\tau)^b\). Thus an identical critical orbit allows different \(y,b\), as in (S40) with the coefficient of \(u^2\) written as \(2b\). For a common scaling coordinate \(xf(L)\), \(f(L)=L^y(\log L)^b\), convergence of the rescaled odd derivative to a nonzero value and a stable first transverse crossing of a continuous even peak give

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle S_L\sim c f(L),\qquad w_h(L)\sim c'/f(L),\qquad
 S_Lw_h(L)\longrightarrow cc'>0 .$}\tag{M20}\end{equation*}
Here \(S_L\) is the central odd slope magnitude and \(w_h\) the positive detuning of the first crossing at fixed height \(h\). If the crossing length is asymptotically proportional to \(\xi\), inversion gives \(\xi\sim C|x|^{-1/y}s^{-b/y}\). A correction \(1/\log M\) or a small irrelevant power in a strip fit \cite{addAmado,addNKS} is a distinct question from a multiplicative log in the limiting detuning law.

\textbf{A marginal field with feedback.} Put \(u=-\Delta_-\) and \(v=|\Delta_+|\) in the notation of \cite[Eqs. (14)-(16)]{addD}. Consider the following analytic class near zero, with the right sides even and odd in the signed odd coordinate, respectively:

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle \begin{aligned}
 \dot u&=-u^3+A v^2+O(u^4+u v^2+v^4),\\
 \dot v&=v[Bu^2+C v^2+O((u+v)^3)],\qquad A,B,C>0 .
 \end{aligned}$}\tag{M21}\end{equation*}
The missing \(uv\) term in \(\dot v\) is an assumption beyond reflection. For fixed small \(u_0>0\), \(v_0\downarrow0\), and a fixed small exit threshold \(v_f>0\), the time to \(v_f\) is

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle T(v_0)\sim D v_0^{-1/p},\qquad p=B/2+3/4,\qquad 0<D<\infty .$}\tag{M22}\end{equation*}
The exact positive-feedback truncation with \(C=1\) is solved in \cite{addW}, (S36)-(S39), including the prefactor integral. For the analytic extension use \(z=\log(v/v_0)\), \(q=u^3/v^2\). Above a positive inward barrier the equation is \(q_z=-(2+3/B)q+3A/B+O(u)q\). The integrated multiplicative error converges to a finite constant on the incoming part of the trajectory. The crossover occurs at \(v\asymp v_0^{3/(2B+3)}\); rescaling the time integral there gives (M22), see (34)-(37). Dropping feedback is singular: at \(A=0,\ u_0>0\) the exact truncation has \(p=(B+1)/2\) \cite[Appendix B]{addD}. For \(A>0,\ u_0=0\) it has \(T\asymp v_0^{-4/3}\).

With a signed initial field differentiable at zero, of magnitude \(v_0(x)\sim\kappa|x|\), \(\kappa>0\), and a smooth odd observable of nonzero limiting linear response, the central gain grows like \(\tau^{B/2}\). For fixed small \(x_0>0\), define the escape width by

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle w_L=\inf\{0<x<x_0:T(v_0(x))\le\tau\}
       \sim \frac{(D/\tau)^p}{\kappa}.$}\end{equation*}
The asymptote follows by bracketing the infimum using (M22). Continuity of the initial fields in a neighborhood of zero gives the exact crossing \(T(v_0(w_L))=\tau\); differentiability at zero alone suffices for the infimum asymptote. Consequently

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle S_L w_L\sim c''(\log L)^{-3/4}.$}\tag{M23}\end{equation*}
The exponent in this product is independent of \(B\). A continuous peak's first fixed-height width can replace \(w_L\) when bracketed by the escape widths for two fixed small positive thresholds. For the exact positive-feedback truncation an even readout with nonzero derivative in the even field and a nonzero limiting central height has curvature \(\mathcal C_L\asymp\tau^{B+1}\); under the same crossing condition \(\mathcal C_L w_h^2\asymp\tau^{-1/2}\). This is a different product from (M23).

If the normalized peak tends to one with the fields and decays to zero after any diverging time past escape, its limit at \(\zeta w_L\) is one for \(0<\zeta<1\) and zero for \(\zeta>1\). Indeed the fraction of the available time needed for escape tends to \(\zeta^{-1/p}\). This argument leaves the edge \(\zeta=1\) free. For the positive-side area \(I_L=\int_0^\infty R_L(x)\,dx\) of the normalized peak, assume \(G_L(z)=R_L(z w_L)\) is uniformly bounded on each compact interval and

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle \lim_{K\to\infty}\limsup_{L\to\infty}
       \int_K^\infty |G_L(z)|\,dz=0 .$}\end{equation*}
Integrating the step limit on \([0,K]\) first gives \(I_L/w_L\to1\) after sending \(K\to\infty\). A broad weak tail can retain finite area even for bounded monotone profiles with the same step limit (quantitative proof, Section 8.2). The escape time (M22) and the slope-width product (M23) are independent of this area assumption.

To infer a network law from (M22) one needs the linear microscopic field, control of the flow up to escape, and a length identification. For example, \(\log L_*(x)\asymp T(\kappa|x|)\) would already give \(\log\xi(x)\asymp |x|^{-4/(2B+3)}\) by (M6). None of the microscopic proofs assumes this identification.

\section{Finite measurements}

\subsection{Published network data}
The original strip calculation through width 128 gave \(2.5\pm0.5\) \cite{addCC}. Slevin and Ohtsuki obtained 2.593 [2.587, 2.598] with irrelevant-field corrections \cite{addSO}. Their curvature fit \cite{addSO2} gave 2.607 [2.598, 2.615] on widths 64-256 and 2.599 [2.583, 2.616] on 96-256; these are overlapping size selections. Dresselhaus, Sbierski and Gruzberg \cite{addD} measured the slope of the mean log radius of the nearest complex twist zero of the reflection determinant, obtaining 2.60(2) for the single-channel series. On squares with transverse periodicity \cite{addG}, the normalized median conductance collapse gives 2.609(7) in Eq. (8) and its integrated area gives \(2.62\pm0.011\) in Fig. 4. The displayed near-Gaussian normalized mean, the median collapse and the median integral are different statistics.

We use the vector bar coordinates from \cite[Fig. 7, CC1]{addD} and \cite[Fig. 4, main panel]{addG}. For five sizes separated by successive factors of two in each series (100 to 1600 and 144 to 2304, respectively), fit \(Y=\log S_L+\mathrm{const}\) or \(Y=-\log I_L\) against log size with inverse squared log half-bars as weights. The weighted power fits give inverse slopes 2.603605 and 2.608605, with weighted residual sums 2.81235 and 2.43936. Dropping the smallest retained point gives 2.63793 and 2.60584; dropping the largest gives 2.59297 and 2.61911. Including size 72 gives 2.60801 for the area. The midpoint deviations from the endpoint lines are +0.007706 and -0.003264, with one-half-bar worst-case radii 0.011774 and 0.005752. Neither sign is resolved by that criterion.

The table gives the minimum multiplier of every plotted vertical half-bar needed to enclose a curve. For shifted log powers the ordinate is \(a+p\log(c+\log(L/400))\), with \(p=B/2\) for the slope and \(p=B/2+3/4\) for the inverse area. The first two columns allow separate shifts. The last requires a common shift, or a common slope for a power, with independent intercepts.

\par\medskip\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.16}\noindent \begin{adjustbox}{max width=\linewidth,center}\begin{tabular}{@{}llll@{}}\toprule
Proxy & Odd slope & Inverse area & Common calibration\\\midrule
Power of size & 1.005944 & 0.984894 & 1.062918\\
Shifted log, \(B=40\) & 0.379786 & 1.792117 & 2.094249\\
Shifted log, \(B=100\) & 0.726025 & 1.317100 & 1.317100\\
Shifted log, \(B=400\) & 0.935867 & 1.069159 & 1.069159\\
\bottomrule\end{tabular}\end{adjustbox}\par\endgroup\medskip
At \(B=40\), even two half-bars leave disjoint shift intervals [51.38872, 53.56369] and [53.65577, 53.89256]. Thus one leading-log proxy fits the odd response closely but bends too much for the area at one half-bar. Using the escape power for inverse area assumes the area tracks the escape width. The step limit alone does not give this calibration; Section 6 supplies sufficient tail and compact-interval bounds. The last column also assumes identical length offsets. The plotted odd slopes come from finite detunings; cubic response affects their value. The area calculation in \cite{addG} uses 200 resampled curves, spline integration and a common normalization. Without the underlying samples and covariance, these multipliers measure plot geometry, not confidence levels. The fitted curves omit higher flow and readout terms. In particular a shifted log with increasing power can approximate a power of size uniformly on any fixed log window.

For the example of \cite[Fig. 6]{addD}, set \(A=2,B=40,C=1,u_0=0.1\) in the exact truncation and integrate to \(v_f=1\). At initial values \(10^{-1},10^{-2},10^{-3}\) the times are 1.96104, 7.24966 and 13.94983. The secant of \(T\) against \(-\log v_0\) over both decades is 2.60333; the two parts give 2.29682 and 2.90985. Between \(10^{-5}\) and \(10^{-10}\) it is 5.15535. The values 2.62 and 3.93 in \cite[Fig. 6]{addD} are finite-range fits for different initial conditions, distinct from these endpoint secants. The secant of \textbf{log time} between \(10^{-80}\) and \(10^{-100}\) is 0.0481960, near \(4/83\). Tightening DOP853 tolerances changes the times by at most \(2.68\times10^{-8}\) relatively; a separate Radau integration in log variables differs by at most \(1.66\times10^{-11}\) on seven inputs. These are flow coordinates. The microscopic detuning map is needed to interpret those windows physically. See the calculation, results and quantitative proof, Sections 8.5-8.6.

\subsection{A pulse in the static network}
For one horizontal incident link let \(D_k(x)=\mathbb E\langle i^2+j^2\rangle_k/k\) in the original Euclidean vertex drawing. Use \(C_k(h)=[D_k(0)-(D_k(h)+D_k(-h))/2]/h^2\). Propagate all of the light cone for 256 independent static phase arrays at \(0,\pm0.03,\pm0.015\), together with two derivatives at zero on the same arrays. The renewed control resamples every phase every step, eliminating interference between histories with the same link counts but different visit times.

At step 64 the center is \(1.099497\pm0.007470\) and the average over signs at 0.03 is \(1.095870\pm0.007419\). Their correlation is 0.99995237. The paired contrast is \(4.029886\pm0.098633\); independent error propagation would give a standard error of 11.70. At half the step size the contrast is \(4.037805\pm0.099354\). The derivative value \(-D_{64}''(0)/2=4.040452\pm0.099596\) resolves a paired finite-step shift of \(-0.010566\pm0.001166\). Errors here are one sampling standard error. The largest measured probability defect was \(9.77\times10^{-15}\).

The exact renewed contrast at 64 steps is 1.934654 to the shown precision. At step four, by contrast, the static value \(1.005074\pm0.015511\) agrees with 0.999400 for renewal; the exact sampling standard error there is 0.015609. Coherent returns matter within this time window. This short-time second moment does not determine the infinite-time diffusion coefficient or the stationary attenuation rate. The propagation, paired results and quantitative proof, Section 9, give all five times and the analytic controls.

\subsection{Laboratory cutoffs}
If the sole cutoff is \(L_{\rm eff}\propto T_{\rm lab}^{-1/z}\) and the peak width is proportional to \(1/f(L_{\rm eff})\), its temperature slope is \(z^{-1}d\log f/d\log L\). For a relevant field it tends to \(y/z\). For a differentiable marginal width with controlled log derivative it decays as \(p/\log(T_0/T_{\rm lab})\). A device size limit, heating or spatial inhomogeneity can flatten either measurement.

Li et al. \cite{addLi} obtained a Hall-slope exponent \(0.42\pm0.01\) from 1.2 K to 12 mK at the 4-to-3 transition in an alloy-disordered two-dimensional electron gas. For widths including 100 and 500 micrometers, saturation moved approximately as \(T_s\propto W^{-1}\); the 1 nA drive was below the observed 2 nA onset of current dependence. Identifying saturation with \(L_\phi=W\) gives \(L_\phi\propto T_{\rm lab}^{-1}\) and, under power scaling, a spatial exponent near 2.38.

In dual-graphite-gated ABA trilayer graphene with 10, 11 and 25 nm spacers, Chanda et al. \cite{addE} distinguish screening by the ratio of magnetic length to gate distance. Screened and unscreened Hall-slope temperature indices were \(0.21\pm0.03\) and \(0.41\pm0.06\). Under the heating model \(\kappa=1/(z\gamma)\), \(\kappa_I=z\kappa/(1+z)\), each paired measurement gives

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-2pt\relax}{$\displaystyle z=\frac{\kappa_I}{\kappa-\kappa_I},\qquad
 \gamma=\frac1{\kappa_I}-\frac1\kappa .$}\end{equation*}
The reported spatial estimates \(2.35\pm0.27\) and \(2.40\pm0.28\) summarize eleven measurements per row, with standard errors across measurements. The nonlinear transformation precedes averaging. The representative 2.2 T width saturates below about 0.65 K. The change of temperature index can arise mainly from dynamics. Kaur et al. \cite{addKaur} find \(0.41\pm0.02\) and \(2.4\pm0.2\) in graphene using an interaction-dependent hopping scale for the spatial inference. Tai et al. \cite{addTai} report thermal indices \(0.40\pm0.06\) unscreened and \(0.22\pm0.01\) screened in a GaAs double well. A comparison to the coherent elastic network needs a separate cutoff calibration. Measuring slopes, fixed-height widths and tails on the same transitions before saturation would test the readout assumptions of Section 6.

\section{The remaining detuning problem}
The agreement among strip, reflection and conductance measurements makes a relevant field near an effective index of 2.60 a working hypothesis. The conditional flow exhibits the competing explanation: similar finite slopes can precede superpolynomial growth. The unresolved quantity is the response of the first barrier and of the log rate to a small fixed signed detuning.

Even a single clockwise plaquette with the exterior opened has an entry of modulus \(r^2t/|1-t^4e^{i\phi}|\). Its geometric mean \(t(1-t^2)\) peaks at \(t=1/\sqrt3\). The reflected plaquette gives \(r(1-r^2)\); the two derivatives have opposite signs at equal turns. Entrywise monotonicity fails. Summing absolute path weights loses interference and has branching factor \(t+r>1\). Nor can (S17) be inverted beyond \(|x|R^2\ll1\): even \(S\) and \(-S\) have identical boundary flows despite a trace distance twice the number of ports.

One witness (M5) for each sufficiently small nonzero \(x\) would establish an isolated divergence. An upper bound on \(L_*\) by a fixed power of \(1/|x|\) would exclude infinite index but still allow oscillation. Superpolynomial onset settles the opposite branch by (M15), allowing infinite lengths. For any proposed positive rate \(f(x)\), a necessary and sufficient sharper condition for \(m(x)\sim f(x)\) is the existence at every sufficiently small nonzero \(x\) of a deterministic finite piece and an admissible witness (M5) with \(\epsilon(x)\to0,\ \theta(x)\le\epsilon(x)\) such that

\begin{equation*}\adjustbox{max width=\dimexpr\linewidth-34pt\relax}{$\displaystyle (1-o(1))f(x)\le(1-\epsilon)h\le m(x)
 \le \frac{\mathbb E_x D_F(b_n,b)+\log 2}{n}
 \le (1+o(1)) f(x).$}\tag{M24}\end{equation*}
Here \(n>0\) is even. Necessity follows by approximating (M4) and taking \(h\) just below \((1-\theta)m\) in the converse of Theorem 2. This relative comparison would retain a leading log factor. The uniform absolute comparison (M8) supplies a different way to measure it via (M10). The value and even the existence of a finite limiting index require off-center estimates at those scales.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25919453/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25919453}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}
\bibitem{TorchbearerWen2026} J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{DOI 10.5281/zenodo.25660333}.
\bibitem{addCC} J. T. Chalker and P. D. Coddington, \emph{Percolation, quantum tunnelling and the integer Hall effect}, J. Phys. C \textbf{21}, 2665 (1988), doi:10.1088/0022-3719/21/14/008, pp. 2669-2676.
\bibitem{addW} J. Wen, \emph{Critical Delocalization and the Two-Dimensional Limit of the Chalker-Coddington Network}, Zenodo v1.0.0, doi:10.5281/zenodo.25826503, 31 December 2026, Theorems 1-2, Propositions 1-3 and Supplemental Material (S1)-(S40).
\bibitem{addABJ} J. Asch, O. Bourget and A. Joye, \emph{Localization Properties of the Chalker-Coddington Model}, Ann. Henri Poincare \textbf{11}, 1341 (2010), arXiv:1001.3625v2, Eq. (7), Propositions 3.3, 5.7 and 7.5, Theorems 6.1 and 7.1.
\bibitem{addABJ2} J. Asch, O. Bourget and A. Joye, \emph{Dynamical Localization of the Chalker-Coddington Model far from Transition}, arXiv:1112.4093v1, Theorems 1.1, 2.1 and 3.2.
\bibitem{addABJI} J. Asch, O. Bourget and A. Joye, \emph{Chirality induced Interface Currents in the Chalker Coddington Model}, arXiv:1708.02120v2, Section 1.
\bibitem{addMT} J. B. Marston and S.-W. Tsai, \emph{The Chalker-Coddington Network Model is Quantum Critical}, arXiv:cond-mat/9812261v2, Eqs. (11)-(13).
\bibitem{addJMZ} M. Janssen, M. Metzler and M. R. Zirnbauer, \emph{Point-Contact Conductances at the Quantum Hall Transition}, Phys. Rev. B \textbf{59}, 15836 (1999), arXiv:cond-mat/9810319v2, Fig. 4.
\bibitem{addKZ} R. Klesse and M. R. Zirnbauer, \emph{Point-Contact Conductances from Density Correlations}, arXiv:cond-mat/0010005v2, Eqs. (4)-(8).
\bibitem{addSadel} C. Sadel, \emph{Relations between transfer and scattering matrices in the presence of hyperbolic channels}, arXiv:1110.0258v2, Eqs. (2.11)-(2.12) and Appendix A.
\bibitem{addGKS} F. Germinet, A. Klein and J. H. Schenker, \emph{Dynamical delocalization in random Landau Hamiltonians}, arXiv:math-ph/0412070, Section 2.
\bibitem{addKitaev} A. Kitaev, \emph{Anyons in an exactly solved model and beyond}, arXiv:cond-mat/0506438v3, Appendix C.1-C.2.
\bibitem{addGNVW} D. Gross, V. Nesme, H. Vogts and R. F. Werner, \emph{Index theory of one dimensional quantum walks and cellular automata}, arXiv:0910.3675v2, Section 6.3.
\bibitem{addFulga} I. C. Fulga, B. van Heck, J. M. Edge and A. R. Akhmerov, \emph{Statistical Topological Insulators}, arXiv:1212.6191v4, Section II.
\bibitem{addSO} K. Slevin and T. Ohtsuki, \emph{Critical exponent for the quantum Hall transition}, Phys. Rev. B \textbf{80}, 041304(R) (2009), arXiv:0905.1163v4, Eq. (2) and Tables I-IV.
\bibitem{addSO2} K. Slevin and T. Ohtsuki, \emph{Finite Size Scaling of the Chalker-Coddington Model}, arXiv:1203.1384v1, Fig. 3 and Table 4.
\bibitem{addD} E. J. Dresselhaus, B. Sbierski and I. A. Gruzberg, \emph{Numerical evidence for marginal scaling at the integer quantum Hall transition}, Ann. Phys. \textbf{435}, 168676 (2021), arXiv:2101.01716v4, Eqs. (14)-(20), Figs. 6-8 and Appendix B.
\bibitem{addG} E. J. Dresselhaus, B. Sbierski and I. A. Gruzberg, \emph{Scaling collapse of longitudinal conductance near the integer quantum Hall transition}, Phys. Rev. Lett. \textbf{129}, 026801 (2022), arXiv:2112.09847v3, Eqs. (4)-(9) and Figs. 1-5.
\bibitem{addZ0} M. R. Zirnbauer, \emph{The integer quantum Hall plateau transition is a current algebra after all}, Nucl. Phys. B \textbf{941}, 458 (2019), arXiv:1805.12555v3, p. 57.
\bibitem{addZ} M. R. Zirnbauer, \emph{Marginal CFT perturbations at the integer quantum Hall transition}, Ann. Phys. \textbf{431}, 168559 (2021), arXiv:2106.01291v1, Section 4, especially the discussion following Eq. (79).
\bibitem{addM} S. Mu, A. A. Saberi and M. R. Zirnbauer, \emph{Multifractality at the Integer Quantum Hall Transition: Acquittal of the Parabolic Law}, arXiv:2606.21679v2, Eqs. (1)-(3), (7) and supplement p. 20.
\bibitem{addAmado} M. Amado, A. V. Malyshev, A. Sedrakyan and F. Dominguez-Adame, \emph{Numerical Study of the Localization Length Critical Index in a Network Model of Plateau-Plateau Transitions in the Quantum Hall Effect}, Phys. Rev. Lett. \textbf{107}, 066402 (2011).
\bibitem{addNKS} W. Nuding, A. Klumper and A. Sedrakyan, \emph{Localization length index and subleading corrections in a Chalker-Coddington model: A numerical study}, Phys. Rev. B \textbf{91}, 115107 (2015), arXiv:1405.4269v1, Eq. (6).
\bibitem{addLi} W. Li et al., \emph{Scaling in Plateau-to-Plateau Transition: A Direct Connection of Quantum Hall Systems with Anderson Localization Model}, arXiv:0905.0885, pp. 4-6 and Figs. 1-4.
\bibitem{addE} T. Chanda et al., \emph{Screening-controlled dynamical criticality in the quantum Hall regime}, arXiv:2607.09244v1, pp. 5-7, Table I, Table S1 and Figs. S1 and S5.
\bibitem{addKaur} Kaur et al., arXiv:2312.06194v3, Eqs. (1), (4)-(5) and Figs. 2-4.
\bibitem{addTai} Tai et al., arXiv:2605.30129, Fig. 4(b) and discussion.
\end{thebibliography}
\end{document}